\documentclass[11pt,a4paper,twoside]{article}
\usepackage[inner=26mm,outer=26mm,top=26.5mm,bottom=25.5mm,headheight=16pt,headsep=7mm,footskip=19pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,amsthm,lmodern,microtype,enumitem,booktabs,needspace}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{183653}
\definecolor{bodyink}{HTML}{172432}
\definecolor{teal}{HTML}{006B61}
\definecolor{slate}{HTML}{8299A8}
\usepackage[colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal,bookmarksnumbered=true,bookmarksdepth=3,pdfauthor={Adam Henriksson},pdftitle={A Counterexample to a Natural Strengthening of Connelly’s Blooming Conjecture},pdfsubject={Revised December 29, 2026},pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\usepackage{array,tikz}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage[font=small,labelfont={bf,color=ink},labelsep=period]{caption}
\definecolor{soft}{HTML}{516874}
\definecolor{lake}{HTML}{087975}
\definecolor{papergray}{HTML}{EFF3F4}
\definecolor{turq}{HTML}{8CCFC4}
\definecolor{sea}{HTML}{67B4B5}
\definecolor{peach}{HTML}{E8A984}
\definecolor{sand}{HTML}{F5D6A4}
\definecolor{clay}{HTML}{A64730}
\IfFileExists{T1opensans-TLF.fd}{%
  \ifdefined\pdfmapfile\pdfmapfile{+opensans.map}\fi
  \newcommand{\TitleFont}{\fontfamily{opensans-TLF}\fontseries{sb}\selectfont}%
}{\newcommand{\TitleFont}{\sffamily\bfseries}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\titleformat{\section}{\normalfont\sffamily\Large\bfseries\color{ink}}{\thesection.}{.58em}{}
\titleformat{\subsection}{\normalfont\sffamily\large\bfseries\color{ink}}{\thesubsection.}{.58em}{}
\titleformat{\subsubsection}{\normalfont\sffamily\normalsize\bfseries\color{ink}}{\thesubsubsection.}{.58em}{}
\titleformat{\paragraph}[runin]{\normalfont\normalsize\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{3.2ex plus .6ex minus .4ex}{1.8ex}
\titlespacing*{\subsection}{0pt}{2.8ex plus .6ex minus .4ex}{1.05ex}
\titlespacing*{\subsubsection}{0pt}{2.2ex plus .4ex minus .2ex}{.85ex}
\titlespacing*{\paragraph}{0pt}{1.6ex plus .4ex minus .2ex}{.47em}
\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}{\normalfont}{}{\color{ink}\bfseries}{.}{.38em}{}
\theoremstyle{result}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.65em}
\newtheorem{theorem}{Theorem}

\numberwithin{equation}{section}
\begin{document}
\color{bodyink}
\thispagestyle{first}
\pdfbookmark[1]{A Counterexample to a Natural Strengthening of Connelly’s Blooming Conjecture}{title}
\begingroup\centering
\vspace*{1mm}
{\fontsize{17.1}{21.5}\selectfont\TitleFont\color{ink}A Counterexample to a Natural Strengthening\\
of Connelly’s Blooming Conjecture\par}
\vspace{11pt}
{\fontsize{12.2}{14.2}\selectfont\color{ink}Adam Henriksson\par}
\vspace{2pt}
{\sffamily\small\color{teal}December 27, 2026\enspace\textperiodcentered\enspace Revised December 29, 2026\par}
\endgroup

\vspace{16pt}
\begingroup\fontsize{10.6}{13.7}\selectfont
\noindent\textcolor{ink}{\textbf{Abstract.}}
We give a negative answer to the question of whether every net of a
convex polyhedron has a blooming. Our counterexample is a right prism
over a unit square. A single polygonal cut through all eight vertices
and across face interiors gives a net of seventeen rigid plates.
For every positive height the net can be laid flat without overlap.
For all sufficiently small heights, however, no continuous collision-free
motion from the folded state reaches \emph{any} planar position, even
if all sixteen hinges may turn in either direction. With the central
plate held fixed, at each instant at least two upper plates lie within
$0.0000101$ of their initial positions. The choice of plates may depend
on the time.
We present a computer-assisted proof, verified in Lean.
The results have not been independently reviewed.
\par\endgroup

\section{Introduction}

Miller and Pak~\cite[\S9]{mp} ask whether a flat hinged model of a
convex polyhedron can always be folded up. We consider the reverse
motion, called a \emph{blooming}. The net is given in
advance~\cite{epp,oma}. No further cuts are allowed. Each piece of a
facet must move rigidly and remain attached along its hinges.
A hinge may reverse direction or turn past the flat position.

Biedl, Lubiw and Sun~\cite{bls} gave a nonconvex polyhedron with a net
that cannot bloom. Following a question of Connelly, Miller and
Pak~\cite[Conjecture~9.12]{mp} conjectured that every convex polyhedron
has \emph{some} net that blooms monotonically. Demaine et al.~\cite{ddh} proved that the source
unfolding blooms and that any net can be made to bloom by further cuts.

\begin{theorem}\label{main}
On the two square faces of the prism
\[
                        K_h=[0,1]^2\times[0,h]
\]
there is a fixed polygonal cut pattern with rational coordinates in
each square. For every $h>0$ the cuts on the squares, together with eight
vertical segments, form a simple polygonal arc through all eight vertices. The seventeen plates joined
by the sixteen hinges have a planar development which is injective
on the entire closed cut disk.

There is an $h_0>0$ such that, for $0<h<h_0$, no motion from the
folded state reaches a planar position, even if the endpoints are
specified only up to congruence.
Here a motion is continuous in time at each material point, preserves
all distances within each plate, keeps the hinges attached and is
injective on the material interior at each time.

More precisely, let $0<h<h_0$ and consider any motion from the
folded state, with no restriction on the final state. Hold the central
lower plate fixed, with the upper square initially at height $h$. The four upper plates form two pairs, one at each of two
diagonally opposite corners. At each instant one can choose from each
pair a plate that is noncoplanar with the central plate and whose
every point is less than $0.0000101$ from its initial position.
The choice may depend on the time.
\end{theorem}

\noindent The same prism admits a monotone blooming for a suitable choice of
edge cuts~\cite[Theorem~2]{do}. Our cut passes through the interiors
of faces. Whether every prescribed edge unfolding of a convex
polyhedron blooms is a separate question~\cite[Conjecture~8.1]{pak}.

\par\needspace{9\baselineskip}
\noindent Pak~\cite[Theorems~1.1 and~1.2, \S\S5--7]{pak} gives edge unfoldings
in which any blooming must turn at least one initially almost
flat hinge through an angle bounded away from zero. We follow Pak in
grouping four branches in pairs. We consider the first time both
turns in a pair have reached a threshold and compare the order
of two layers. The marked distances
and slope $1/30$ below also come from that construction. In our prism
two parallel hinges separated by a narrow strip take the place of
one hinge. We allow both to turn freely. To control their combined
turn we compare two rays in a cross section. When two limiting planes
coincide, we determine the order of the plates by following a path
across a strip of positive width.

\section{The cut and its development}\label{sec:cut}
Let $O=(0,0)$, $V=(1,0)$, $O'=(1,1)$, $W=(0,1)$ and write
$R(X,Y)=(1-X,1-Y)$. Use the following charts on both caps, with
coordinates directed into the square.
\[
 G_0(x,y)=(y,x),\qquad G_3(x,y)=(x,y),\qquad
 G_{i+2}=R\circ G_i .
\]
Indices are taken modulo four. Branch $i$ has its first hinge on
$x=0$ in chart $G_i$. Its partner is $j=3-i$, so $G_j(y,x)=G_i(x,y)$.
The origins of charts $0$ and $3$ are at $O$, and those of charts
$2$ and $1$ are at $O'$. Thus the pairs in Theorem~\ref{main} are
$(U_0,U_3)$ and $(U_2,U_1)$.
Set
\[
 S=10^{-5},\quad C=\sqrt{1-S^2},\quad \tau=1-C,\quad
 a=S^2,\quad \mu=1/30,\quad \ell=10^{-12}.
\]
All finite decimals in this paper are exact.

\subsection{Seventeen plates}
There is a central plate $B$ on the lower cap. Branch $i$ is the chain
\[
        B\ \text{---}\ \mathcal E_i\ \text{---}\ U_i\
          \text{---}\ \mathcal F_i\ \text{---}\ L_i .
\]
Here $U_i$ belongs to the upper cap, $L_i$ to the lower, and
$\mathcal E_i,\mathcal F_i$ are vertical rectangles. In chart $G_i$ the
attachments of $\mathcal E_i$ have $x=0,\ y\in I_j$, and those of
$\mathcal F_i$ have $y=0,\ x\in J_i$. Thus on the side $G_i(t,0)$
the strips $\mathcal E_j$ and $\mathcal F_i$ occupy $I_i$ and $J_i$,
respectively. We mark the parameters $E_i$ and $F$ in these intervals.
\[
\begin{array}{c|cc|cc}
     & I_i & J_i & E_i & F\\ \hline
 i\ {\rm even} &[.15,1]&[0,.15]& .20 & .10\\
 i\ {\rm odd}  &[0,.075]&[.075,1]& .05 & .10
\end{array}
\]
In particular $E_i\in\operatorname{int} I_i$ and $F\in\operatorname{int} J_i$.
The coordinate $d$ on either strip runs from $0$ at the parent to $h$ at
the child. The strip parameters are $(d,y)$ on $\mathcal E_i$ and $(x,d)$ on
$\mathcal F_i$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6.9cm,y=6.9cm,line join=round,line cap=round]
\begin{scope}[shift={(0,0)}]
\path[fill=papergray,draw=ink,line width=.42pt] (0,0)--(0.148418,0)--(0.148418,0.021087)--(0.11841,0.021087)--(0.11841,0.042174)--(0.073804,0.042174)--(0.073804,0.03163)--(0.06326,0.03163)--(0.06326,0.052717)--(0.11841,0.052717)--(0.11841,0.08678)--(0.148418,0.08678)--(0.148418,0.097324)--(0.902676,0.097324)--(1,0)--(1,0.790754)--(0.978913,0.790754)--(0.978913,0.722222)--(0.947283,0.722222)--(0.947283,0.711679)--(0.989457,0.711679)--(0.989457,0.328873)--(0.892133,0.328873)--(0.892133,0.732766)--(0.91322,0.732766)--(0.91322,0.88159)--(0.947283,0.88159)--(0.947283,0.947283)--(1,1)--(0.851582,1)--(0.851582,0.978913)--(0.88159,0.978913)--(0.88159,0.957826)--(0.926196,0.957826)--(0.926196,0.96837)--(0.93674,0.96837)--(0.93674,0.947283)--(0.88159,0.947283)--(0.88159,0.91322)--(0.851582,0.91322)--(0.851582,0.902676)--(0.097324,0.902676)--(0,1)--(0,0.209246)--(0.021087,0.209246)--(0.021087,0.277778)--(0.052717,0.277778)--(0.052717,0.288321)--(0.010543,0.288321)--(0.010543,0.671127)--(0.107867,0.671127)--(0.107867,0.267234)--(0.08678,0.267234)--(0.08678,0.11841)--(0.052717,0.11841)--(0.052717,0.052717)--cycle;
\path[fill=turq,draw=ink,line width=.42pt] (0,0)--(0.052717,0.052717)--(0.052717,0.11841)--(0.08678,0.11841)--(0.08678,0.267234)--(0.107867,0.267234)--(0.107867,0.671127)--(0.010543,0.671127)--(0.010543,0.288321)--(0.052717,0.288321)--(0.052717,0.277778)--(0.021087,0.277778)--(0.021087,0.209246)--(0,0.209246)--cycle;
\path[fill=turq,draw=ink,line width=.42pt] (1,1)--(0.947283,0.947283)--(0.947283,0.88159)--(0.91322,0.88159)--(0.91322,0.732766)--(0.892133,0.732766)--(0.892133,0.328873)--(0.989457,0.328873)--(0.989457,0.711679)--(0.947283,0.711679)--(0.947283,0.722222)--(0.978913,0.722222)--(0.978913,0.790754)--(1,0.790754)--cycle;
\path[fill=sand,draw=ink,line width=.42pt] (0.148418,0)--(1,0)--(0.902676,0.097324)--(0.148418,0.097324)--(0.148418,0.08678)--(0.11841,0.08678)--(0.11841,0.052717)--(0.06326,0.052717)--(0.06326,0.03163)--(0.073804,0.03163)--(0.073804,0.042174)--(0.11841,0.042174)--(0.11841,0.021087)--(0.148418,0.021087)--cycle;
\path[fill=sand,draw=ink,line width=.42pt] (0.851582,1)--(0,1)--(0.097324,0.902676)--(0.851582,0.902676)--(0.851582,0.91322)--(0.88159,0.91322)--(0.88159,0.947283)--(0.93674,0.947283)--(0.93674,0.96837)--(0.926196,0.96837)--(0.926196,0.957826)--(0.88159,0.957826)--(0.88159,0.978913)--(0.851582,0.978913)--cycle;
\fill[ink] (0,0) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (0,-0.055) {$O$};
\fill[ink] (1,0) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (1,-0.055) {$V$};
\fill[ink] (1,1) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (1,1.055) {$O'$};
\fill[ink] (0,1) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (0,1.055) {$W$};
\node[text=ink,font=\small] at (0.501784,0.491078) {$B$};
\node[inner sep=0.4pt,text=ink,font=\scriptsize] at (0.054,0.16) {$L_0$};
\node[inner sep=0.4pt,text=ink,font=\scriptsize] at (0.946,0.84) {$L_2$};
\node[inner sep=0.4pt,text=ink,font=\scriptsize] at (0.191301,0.04855) {$L_3$};
\node[inner sep=0.4pt,text=ink,font=\scriptsize] at (0.119926,0.95145) {$L_1$};
\node[text=ink,font=\small\sffamily] at (0.5,1.07) {\textbf{Lower cap}};
\end{scope}
\begin{scope}[shift={(1.2,0)}]
\path[fill=sand,draw=ink,line width=.42pt] (1,0)--(0.979044,0.020956)--(0.365664,0.020956)--(0.365664,0.344707)--(0.832348,0.344707)--(0.832348,0.125739)--(0.881247,0.125739)--(0.881247,0.055884)--(0.902203,0.055884)--(0.902203,0.069855)--(0.958087,0.069855)--(0.958087,0.090811)--(0.979044,0.090811)--(0.979044,0.702042)--(0.702042,0.702042)--(0.702042,0.979044)--(0.676249,0.979044)--(0.676249,0.634336)--(0.5,0.634336)--(0.5,0.365664)--(0.323751,0.365664)--(0.323751,0.020956)--(0.297958,0.020956)--(0.297958,0.297958)--(0.020956,0.297958)--(0.020956,0.909189)--(0.041913,0.909189)--(0.041913,0.930145)--(0.097797,0.930145)--(0.097797,0.944116)--(0.118753,0.944116)--(0.118753,0.874261)--(0.167652,0.874261)--(0.167652,0.655293)--(0.634336,0.655293)--(0.634336,0.979044)--(0.020956,0.979044)--(0,1)--(0,0.245567)--(0.034927,0.245567)--(0.034927,0.174637)--(0.181623,0.174637)--(0.181623,0.160666)--(0.034927,0.160666)--(0.034927,0.13971)--(0.290973,0.13971)--(0.290973,0.013971)--(0.330736,0.013971)--(0.330736,0.358678)--(0.846319,0.358678)--(0.846319,0.620365)--(0.683235,0.620365)--(0.683235,0.972058)--(0.695056,0.972058)--(0.695056,0.627351)--(0.874261,0.627351)--(0.874261,0.61338)--(0.972058,0.61338)--(0.972058,0.38662)--(0.874261,0.38662)--(0.874261,0.146695)--(0.895218,0.146695)--(0.895218,0.083826)--(0.951102,0.083826)--(0.951102,0.07684)--(0.895218,0.07684)--(0.895218,0.062869)--(0.888232,0.062869)--(0.888232,0.132724)--(0.846319,0.132724)--(0.846319,0.351693)--(0.337722,0.351693)--(0.337722,0.006985)--(0.283987,0.006985)--(0.283987,0.034927)--(0.205266,0.034927)--(0.205266,0)--cycle;
\path[fill=peach,draw=ink,line width=.42pt] (0,1)--(0.020956,0.979044)--(0.634336,0.979044)--(0.634336,0.655293)--(0.167652,0.655293)--(0.167652,0.874261)--(0.118753,0.874261)--(0.118753,0.944116)--(0.097797,0.944116)--(0.097797,0.930145)--(0.041913,0.930145)--(0.041913,0.909189)--(0.020956,0.909189)--(0.020956,0.297958)--(0.297958,0.297958)--(0.297958,0.020956)--(0.323751,0.020956)--(0.323751,0.365664)--(0.5,0.365664)--(0.5,0.634336)--(0.676249,0.634336)--(0.676249,0.979044)--(0.702042,0.979044)--(0.702042,0.702042)--(0.979044,0.702042)--(0.979044,0.090811)--(0.958087,0.090811)--(0.958087,0.069855)--(0.902203,0.069855)--(0.902203,0.055884)--(0.881247,0.055884)--(0.881247,0.125739)--(0.832348,0.125739)--(0.832348,0.344707)--(0.365664,0.344707)--(0.365664,0.020956)--(0.979044,0.020956)--(1,0)--(1,0.754433)--(0.965073,0.754433)--(0.965073,0.825363)--(0.818377,0.825363)--(0.818377,0.839334)--(0.965073,0.839334)--(0.965073,0.86029)--(0.709027,0.86029)--(0.709027,0.986029)--(0.669264,0.986029)--(0.669264,0.641322)--(0.153681,0.641322)--(0.153681,0.379635)--(0.316765,0.379635)--(0.316765,0.027942)--(0.304944,0.027942)--(0.304944,0.372649)--(0.125739,0.372649)--(0.125739,0.38662)--(0.027942,0.38662)--(0.027942,0.61338)--(0.125739,0.61338)--(0.125739,0.853305)--(0.104782,0.853305)--(0.104782,0.916174)--(0.048898,0.916174)--(0.048898,0.92316)--(0.104782,0.92316)--(0.104782,0.937131)--(0.111768,0.937131)--(0.111768,0.867276)--(0.153681,0.867276)--(0.153681,0.648307)--(0.662278,0.648307)--(0.662278,0.993015)--(0.716013,0.993015)--(0.716013,0.965073)--(0.794734,0.965073)--(0.794734,1)--cycle;
\path[fill=turq,draw=ink,line width=.42pt] (0,0)--(0.205266,0)--(0.205266,0.034927)--(0.283987,0.034927)--(0.283987,0.006985)--(0.337722,0.006985)--(0.337722,0.351693)--(0.846319,0.351693)--(0.846319,0.132724)--(0.888232,0.132724)--(0.888232,0.062869)--(0.895218,0.062869)--(0.895218,0.07684)--(0.951102,0.07684)--(0.951102,0.083826)--(0.895218,0.083826)--(0.895218,0.146695)--(0.874261,0.146695)--(0.874261,0.38662)--(0.972058,0.38662)--(0.972058,0.61338)--(0.874261,0.61338)--(0.874261,0.627351)--(0.695056,0.627351)--(0.695056,0.972058)--(0.683235,0.972058)--(0.683235,0.620365)--(0.846319,0.620365)--(0.846319,0.358678)--(0.330736,0.358678)--(0.330736,0.013971)--(0.290973,0.013971)--(0.290973,0.13971)--(0.034927,0.13971)--(0.034927,0.160666)--(0.181623,0.160666)--(0.181623,0.174637)--(0.034927,0.174637)--(0.034927,0.245567)--(0,0.245567)--cycle;
\path[fill=sea,draw=ink,line width=.42pt] (1,1)--(0.794734,1)--(0.794734,0.965073)--(0.716013,0.965073)--(0.716013,0.993015)--(0.662278,0.993015)--(0.662278,0.648307)--(0.153681,0.648307)--(0.153681,0.867276)--(0.111768,0.867276)--(0.111768,0.937131)--(0.104782,0.937131)--(0.104782,0.92316)--(0.048898,0.92316)--(0.048898,0.916174)--(0.104782,0.916174)--(0.104782,0.853305)--(0.125739,0.853305)--(0.125739,0.61338)--(0.027942,0.61338)--(0.027942,0.38662)--(0.125739,0.38662)--(0.125739,0.372649)--(0.304944,0.372649)--(0.304944,0.027942)--(0.316765,0.027942)--(0.316765,0.379635)--(0.153681,0.379635)--(0.153681,0.641322)--(0.669264,0.641322)--(0.669264,0.986029)--(0.709027,0.986029)--(0.709027,0.86029)--(0.965073,0.86029)--(0.965073,0.839334)--(0.818377,0.839334)--(0.818377,0.825363)--(0.965073,0.825363)--(0.965073,0.754433)--(1,0.754433)--cycle;
\fill[ink] (0,0) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (0,-0.055) {$O$};
\fill[ink] (1,0) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (1,-0.055) {$V$};
\fill[ink] (1,1) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (1,1.055) {$O'$};
\fill[ink] (0,1) circle (1.3pt);
\node[font=\footnotesize,text=ink] at (0,1.055) {$W$};
\node[text=ink,font=\small] at (0.330483,0.815836) {$U_3$};
\node[text=ink,font=\small] at (0.526766,0.184164) {$U_1$};
\node[text=ink,font=\small] at (0.069963,0.069963) {$U_0$};
\node[text=ink,font=\small] at (0.855093,0.930037) {$U_2$};
\node[text=ink,font=\small\sffamily] at (0.5,1.07) {\textbf{Upper cap}};
\end{scope}
\end{tikzpicture}
\caption{The two square caps in the same coordinates. The lower cap has a
central plate and four leaves. The upper cap has four plates. We have
widened the narrow channels for clarity. See Table~\ref{tab:vertices}
for the exact coordinates.}
\label{fig:caps}
\end{figure}

The vertex lists in Table~\ref{tab:vertices} determine all cap boundaries.
The vertical cuts lie above the following points, in traversal order.
\[
 O,\quad (0,.15),\quad (.075,0),\quad V,\quad W,\quad
 (.925,1),\quad (1,.85),\quad O'.
\]
Start at height $h$ above $O$, descend to the lower cap and
alternate cap arcs with vertical segments until reaching height $h$
above $O'$. The first cap arc is the
interior part of the boundary of $L_0$. The second is the interior part of
the boundary of $U_0$ in reverse order, and the third is the corresponding
part of $L_3$ in reverse order. The middle arc separates $U_3$ and $U_1$.
To finish, take the half-turn images of the third, second and first
arcs, traversing each backwards.

\subsection{Verification of the cut}
Multiply both coordinates by $10^{18}$, so that all vertices have
integer coordinates. Join the last vertex of each polygon to the first. Inside a cap, each interface occurs once in each direction and the
remaining edges partition the rim, with the assignments in the interval
table. In particular the two ends of each strip have the same interval on
opposite caps. For the interior arcs we test the bounding intervals of
nonincident segments for separation, test consecutive segments for
intersection only at the common endpoint, and check that all points
except the designated ends are inside the square. These checks apply
also to distinct arcs of the same cap. The $52$ lower and $76+37$ upper segments
with the eight verticals give a simple arc of $173$ segments.

For a point $z$ off the edges, count signed crossings of the
horizontal ray from $z$ to the right. The contribution of the directed
edge $AB$ is
\[
  \bigl(\mathbf 1_{B_y>z_y}-\mathbf 1_{A_y>z_y}\bigr)
  \mathbf 1_{(B_y-A_y)\det(A-z,B-z)>0}.
\]
The sum is one in the interior and zero outside. One can check the values
on each horizontal band between consecutive vertex ordinates by ordering
the crossings. The half-open convention handles the vertex levels.
The oriented sums for each cap add to the square's winding number by
cancellation. Thus the closed plates cover the two squares, with disjoint
interiors. The simple polygonal boundaries enclose disks. Attaching successive
disks by whole boundary intervals along the four chains gives a disk.

\subsection{The exact planar embedding}
Keep $B$ fixed. The following table gives local planar coordinates in $G_i$
for each plate of branch $i$. The formulas extend to the boundary.
\[
\begin{array}{c|cccc}
 &\mathcal E_i& U_i &\mathcal F_i &L_i\\ \hline
 &(-d,y)&(-h-x,y)&(-h-x,-d)&(-h-x,-h-y)
\end{array}
\]
These are isometries agreeing along the stipulated hinges. We check that
there are no further identifications. Assign strip ends at $d=0,h$ to the
adjacent cap plates. Classify each planar coordinate by the five intervals
\[
 (-\infty,-h],\quad(-h,0),\quad [0,1],\quad(1,1+h),\quad[1+h,\infty).
\]
Number the intervals from $0$ to $4$. In local coordinates the four
entries in the table have interval pairs $(1,2),(0,2),(0,1),(0,0)$ respectively. The central plate
has pair $(2,2)$. Swapping coordinates and reversing the interval order
according to $G_i$, we find that only the two leaves at a common
corner share a box. Their planar maps are the same half-turn and translation in physical
cap coordinates. For the two leaves at $O$ the vertex table gives
\[
  L_0\subseteq\{X\le.001\}\cup\{Y\ge.038\},\qquad
  L_3\subseteq\{X\ge.0018\}\cap\{Y\le.026\}.
\]
Thus these two closed polygons are disjoint. The same holds at $O'$ by
the half-turn $R$. This proves simplicity of the closed development
shown in Figure~\ref{fig:net}. In particular each hinge interior has a full disk
neighbourhood and each hinge end is on the boundary, being approached by
points on the free end edge of a strip.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=3.86cm,y=3.86cm,line join=round,line cap=round]
\path[fill=papergray,draw=ink,line width=.36pt] (0.000000,0.000000)--(0.238680,0.000000)--(0.238680,0.035971)--(0.223022,0.035971)--(0.223022,0.050360)--(0.093525,0.050360)--(0.093525,0.043165)--(0.086331,0.043165)--(0.086331,0.071942)--(0.223022,0.071942)--(0.223022,0.172662)--(0.238680,0.172662)--(0.238680,0.187050)--(0.812950,0.187050)--(1.000000,0.000000)--(1.000000,0.729581)--(0.964029,0.729581)--(0.964029,0.684934)--(0.928058,0.684934)--(0.928058,0.670546)--(0.971223,0.670546)--(0.971223,0.410707)--(0.784173,0.410707)--(0.784173,0.699323)--(0.827338,0.699323)--(0.827338,0.776978)--(0.928058,0.776978)--(0.928058,0.928058)--(1.000000,1.000000)--(0.761320,1.000000)--(0.761320,0.964029)--(0.776978,0.964029)--(0.776978,0.949640)--(0.906475,0.949640)--(0.906475,0.956835)--(0.913669,0.956835)--(0.913669,0.928058)--(0.776978,0.928058)--(0.776978,0.827338)--(0.761320,0.827338)--(0.761320,0.812950)--(0.187050,0.812950)--(0.000000,1.000000)--(0.000000,0.270419)--(0.035971,0.270419)--(0.035971,0.315066)--(0.071942,0.315066)--(0.071942,0.329454)--(0.028777,0.329454)--(0.028777,0.589293)--(0.215827,0.589293)--(0.215827,0.300677)--(0.172662,0.300677)--(0.172662,0.223022)--(0.071942,0.223022)--(0.071942,0.071942)--cycle;
\node[inner sep=0pt,text=ink,font=\footnotesize] at (0.500000,0.500000) {$B$};
\path[fill=turq,draw=ink,line width=.36pt] (0.000000,-0.130000)--(0.238680,-0.130000)--(0.238680,-0.165971)--(0.300677,-0.165971)--(0.300677,-0.137194)--(0.360347,-0.137194)--(0.360347,-0.504736)--(0.812950,-0.504736)--(0.812950,-0.295468)--(0.856115,-0.295468)--(0.856115,-0.216331)--(0.863309,-0.216331)--(0.863309,-0.237914)--(0.935252,-0.237914)--(0.935252,-0.245108)--(0.863309,-0.245108)--(0.863309,-0.309856)--(0.841727,-0.309856)--(0.841727,-0.540707)--(0.971223,-0.540707)--(0.971223,-0.719293)--(0.841727,-0.719293)--(0.841727,-0.733682)--(0.670546,-0.733682)--(0.670546,-1.101223)--(0.661236,-1.101223)--(0.661236,-0.726488)--(0.812950,-0.726488)--(0.812950,-0.511930)--(0.353153,-0.511930)--(0.353153,-0.144388)--(0.307871,-0.144388)--(0.307871,-0.302662)--(0.035971,-0.302662)--(0.035971,-0.324245)--(0.215827,-0.324245)--(0.215827,-0.338633)--(0.035971,-0.338633)--(0.035971,-0.400419)--(0.000000,-0.400419)--cycle;
\path[fill=sand,draw=ink,line width=.36pt] (-1.130000,0.000000)--(-1.108417,0.021583)--(-0.519124,0.021583)--(-0.519124,0.367541)--(-0.928561,0.367541)--(-0.928561,0.158273)--(-0.978921,0.158273)--(-0.978921,0.079137)--(-1.000504,0.079137)--(-1.000504,0.100719)--(-1.072446,0.100719)--(-1.072446,0.122302)--(-1.108417,0.122302)--(-1.108417,0.677740)--(-0.807740,0.677740)--(-0.807740,0.978417)--(-0.784041,0.978417)--(-0.784041,0.610876)--(-0.630000,0.610876)--(-0.630000,0.389124)--(-0.475959,0.389124)--(-0.475959,0.021583)--(-0.452260,0.021583)--(-0.452260,0.322260)--(-0.151583,0.322260)--(-0.151583,0.877698)--(-0.187554,0.877698)--(-0.187554,0.899281)--(-0.259496,0.899281)--(-0.259496,0.920863)--(-0.281079,0.920863)--(-0.281079,0.841727)--(-0.331439,0.841727)--(-0.331439,0.632459)--(-0.740876,0.632459)--(-0.740876,0.978417)--(-0.151583,0.978417)--(-0.130000,1.000000)--(-0.130000,0.270419)--(-0.165971,0.270419)--(-0.165971,0.208633)--(-0.345827,0.208633)--(-0.345827,0.194245)--(-0.165971,0.194245)--(-0.165971,0.172662)--(-0.437871,0.172662)--(-0.437871,0.014388)--(-0.483153,0.014388)--(-0.483153,0.381930)--(-0.942950,0.381930)--(-0.942950,0.596488)--(-0.791236,0.596488)--(-0.791236,0.971223)--(-0.800546,0.971223)--(-0.800546,0.603682)--(-0.971727,0.603682)--(-0.971727,0.589293)--(-1.101223,0.589293)--(-1.101223,0.410707)--(-0.971727,0.410707)--(-0.971727,0.179856)--(-0.993309,0.179856)--(-0.993309,0.115108)--(-1.065252,0.115108)--(-1.065252,0.107914)--(-0.993309,0.107914)--(-0.993309,0.086331)--(-0.986115,0.086331)--(-0.986115,0.165468)--(-0.942950,0.165468)--(-0.942950,0.374736)--(-0.490347,0.374736)--(-0.490347,0.007194)--(-0.430677,0.007194)--(-0.430677,0.035971)--(-0.368680,0.035971)--(-0.368680,0.000000)--cycle;
\path[fill=turq,draw=ink,line width=.36pt] (-0.130000,-0.130000)--(-0.201942,-0.201942)--(-0.201942,-0.353022)--(-0.302662,-0.353022)--(-0.302662,-0.430677)--(-0.345827,-0.430677)--(-0.345827,-0.719293)--(-0.158777,-0.719293)--(-0.158777,-0.459454)--(-0.201942,-0.459454)--(-0.201942,-0.445066)--(-0.165971,-0.445066)--(-0.165971,-0.400419)--(-0.130000,-0.400419)--cycle;
\path[fill=sand,draw=ink,line width=.36pt] (-0.368680,-0.130000)--(-1.130000,-0.130000)--(-0.942950,-0.317050)--(-0.368680,-0.317050)--(-0.368680,-0.302662)--(-0.353022,-0.302662)--(-0.353022,-0.201942)--(-0.216331,-0.201942)--(-0.216331,-0.173165)--(-0.223525,-0.173165)--(-0.223525,-0.180360)--(-0.353022,-0.180360)--(-0.353022,-0.165971)--(-0.368680,-0.165971)--cycle;
\path[fill=clay!30!white,draw=ink,line width=.36pt] (0.000000,-0.130000)--(0.238680,-0.130000)--(0.238680,0.000000)--(0.000000,0.000000)--cycle;
\draw[white,line width=.68pt] (0.000000,-0.130000)--(0.238680,-0.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (0.000000,-0.130000)--(0.238680,-0.130000);
\draw[white,line width=.68pt] (0.000000,0.000000)--(0.238680,0.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (0.000000,0.000000)--(0.238680,0.000000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (0.119340,-0.065000) {$\mathcal E_0$};
\path[fill=clay!30!white,draw=ink,line width=.36pt] (-0.130000,0.270419)--(0.000000,0.270419)--(0.000000,1.000000)--(-0.130000,1.000000)--cycle;
\draw[white,line width=.68pt] (-0.130000,0.270419)--(-0.130000,1.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (-0.130000,0.270419)--(-0.130000,1.000000);
\draw[white,line width=.68pt] (0.000000,0.270419)--(0.000000,1.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (0.000000,0.270419)--(0.000000,1.000000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (-0.065000,0.635209) {$\mathcal E_3$};
\path[fill=clay!30!white,draw=ink,line width=.36pt] (-0.130000,-0.400419)--(0.000000,-0.400419)--(0.000000,-0.130000)--(-0.130000,-0.130000)--cycle;
\draw[white,line width=.68pt] (-0.130000,-0.400419)--(-0.130000,-0.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (-0.130000,-0.400419)--(-0.130000,-0.130000);
\draw[white,line width=.68pt] (0.000000,-0.400419)--(0.000000,-0.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (0.000000,-0.400419)--(0.000000,-0.130000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (-0.065000,-0.265209) {$\mathcal F_0$};
\path[fill=clay!30!white,draw=ink,line width=.36pt] (-1.130000,-0.130000)--(-0.368680,-0.130000)--(-0.368680,0.000000)--(-1.130000,0.000000)--cycle;
\draw[white,line width=.68pt] (-1.130000,-0.130000)--(-0.368680,-0.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (-1.130000,-0.130000)--(-0.368680,-0.130000);
\draw[white,line width=.68pt] (-1.130000,0.000000)--(-0.368680,0.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (-1.130000,0.000000)--(-0.368680,0.000000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (-0.749340,-0.065000) {$\mathcal F_3$};
\node[inner sep=0pt,text=ink,font=\scriptsize] at (0.153000,-0.219000) {$U_0$};
\node[inner sep=0pt,text=ink,font=\footnotesize] at (-0.440000,0.830000) {$U_3$};
\node[inner sep=0pt,text=ink,font=\scriptsize] at (-0.255000,-0.595000) {$L_0$};
\node[inner sep=0pt,text=ink,font=\scriptsize] at (-0.690000,-0.224000) {$L_3$};
\path[fill=sea,draw=ink,line width=.36pt] (1.000000,1.130000)--(0.761320,1.130000)--(0.761320,1.165971)--(0.699323,1.165971)--(0.699323,1.137194)--(0.639653,1.137194)--(0.639653,1.504736)--(0.187050,1.504736)--(0.187050,1.295468)--(0.143885,1.295468)--(0.143885,1.216331)--(0.136691,1.216331)--(0.136691,1.237914)--(0.064748,1.237914)--(0.064748,1.245108)--(0.136691,1.245108)--(0.136691,1.309856)--(0.158273,1.309856)--(0.158273,1.540707)--(0.028777,1.540707)--(0.028777,1.719293)--(0.158273,1.719293)--(0.158273,1.733682)--(0.329454,1.733682)--(0.329454,2.101223)--(0.338764,2.101223)--(0.338764,1.726488)--(0.187050,1.726488)--(0.187050,1.511930)--(0.646847,1.511930)--(0.646847,1.144388)--(0.692129,1.144388)--(0.692129,1.302662)--(0.964029,1.302662)--(0.964029,1.324245)--(0.784173,1.324245)--(0.784173,1.338633)--(0.964029,1.338633)--(0.964029,1.400419)--(1.000000,1.400419)--cycle;
\path[fill=peach,draw=ink,line width=.36pt] (2.130000,1.000000)--(2.108417,0.978417)--(1.519124,0.978417)--(1.519124,0.632459)--(1.928561,0.632459)--(1.928561,0.841727)--(1.978921,0.841727)--(1.978921,0.920863)--(2.000504,0.920863)--(2.000504,0.899281)--(2.072446,0.899281)--(2.072446,0.877698)--(2.108417,0.877698)--(2.108417,0.322260)--(1.807740,0.322260)--(1.807740,0.021583)--(1.784041,0.021583)--(1.784041,0.389124)--(1.630000,0.389124)--(1.630000,0.610876)--(1.475959,0.610876)--(1.475959,0.978417)--(1.452260,0.978417)--(1.452260,0.677740)--(1.151583,0.677740)--(1.151583,0.122302)--(1.187554,0.122302)--(1.187554,0.100719)--(1.259496,0.100719)--(1.259496,0.079137)--(1.281079,0.079137)--(1.281079,0.158273)--(1.331439,0.158273)--(1.331439,0.367541)--(1.740876,0.367541)--(1.740876,0.021583)--(1.151583,0.021583)--(1.130000,0.000000)--(1.130000,0.729581)--(1.165971,0.729581)--(1.165971,0.791367)--(1.345827,0.791367)--(1.345827,0.805755)--(1.165971,0.805755)--(1.165971,0.827338)--(1.437871,0.827338)--(1.437871,0.985612)--(1.483153,0.985612)--(1.483153,0.618070)--(1.942950,0.618070)--(1.942950,0.403512)--(1.791236,0.403512)--(1.791236,0.028777)--(1.800546,0.028777)--(1.800546,0.396318)--(1.971727,0.396318)--(1.971727,0.410707)--(2.101223,0.410707)--(2.101223,0.589293)--(1.971727,0.589293)--(1.971727,0.820144)--(1.993309,0.820144)--(1.993309,0.884892)--(2.065252,0.884892)--(2.065252,0.892086)--(1.993309,0.892086)--(1.993309,0.913669)--(1.986115,0.913669)--(1.986115,0.834532)--(1.942950,0.834532)--(1.942950,0.625264)--(1.490347,0.625264)--(1.490347,0.992806)--(1.430677,0.992806)--(1.430677,0.964029)--(1.368680,0.964029)--(1.368680,1.000000)--cycle;
\path[fill=turq,draw=ink,line width=.36pt] (1.130000,1.130000)--(1.201942,1.201942)--(1.201942,1.353022)--(1.302662,1.353022)--(1.302662,1.430677)--(1.345827,1.430677)--(1.345827,1.719293)--(1.158777,1.719293)--(1.158777,1.459454)--(1.201942,1.459454)--(1.201942,1.445066)--(1.165971,1.445066)--(1.165971,1.400419)--(1.130000,1.400419)--cycle;
\path[fill=sand,draw=ink,line width=.36pt] (1.368680,1.130000)--(2.130000,1.130000)--(1.942950,1.317050)--(1.368680,1.317050)--(1.368680,1.302662)--(1.353022,1.302662)--(1.353022,1.201942)--(1.216331,1.201942)--(1.216331,1.173165)--(1.223525,1.173165)--(1.223525,1.180360)--(1.353022,1.180360)--(1.353022,1.165971)--(1.368680,1.165971)--cycle;
\path[fill=clay!30!white,draw=ink,line width=.36pt] (1.000000,1.130000)--(0.761320,1.130000)--(0.761320,1.000000)--(1.000000,1.000000)--cycle;
\draw[white,line width=.68pt] (1.000000,1.130000)--(0.761320,1.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (1.000000,1.130000)--(0.761320,1.130000);
\draw[white,line width=.68pt] (1.000000,1.000000)--(0.761320,1.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (1.000000,1.000000)--(0.761320,1.000000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (0.880660,1.065000) {$\mathcal E_2$};
\path[fill=clay!30!white,draw=ink,line width=.36pt] (1.130000,0.729581)--(1.000000,0.729581)--(1.000000,0.000000)--(1.130000,0.000000)--cycle;
\draw[white,line width=.68pt] (1.130000,0.729581)--(1.130000,0.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (1.130000,0.729581)--(1.130000,0.000000);
\draw[white,line width=.68pt] (1.000000,0.729581)--(1.000000,0.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (1.000000,0.729581)--(1.000000,0.000000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (1.065000,0.364791) {$\mathcal E_1$};
\path[fill=clay!30!white,draw=ink,line width=.36pt] (1.130000,1.400419)--(1.000000,1.400419)--(1.000000,1.130000)--(1.130000,1.130000)--cycle;
\draw[white,line width=.68pt] (1.130000,1.400419)--(1.130000,1.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (1.130000,1.400419)--(1.130000,1.130000);
\draw[white,line width=.68pt] (1.000000,1.400419)--(1.000000,1.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (1.000000,1.400419)--(1.000000,1.130000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (1.065000,1.265209) {$\mathcal F_2$};
\path[fill=clay!30!white,draw=ink,line width=.36pt] (2.130000,1.130000)--(1.368680,1.130000)--(1.368680,1.000000)--(2.130000,1.000000)--cycle;
\draw[white,line width=.68pt] (2.130000,1.130000)--(1.368680,1.130000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (2.130000,1.130000)--(1.368680,1.130000);
\draw[white,line width=.68pt] (2.130000,1.000000)--(1.368680,1.000000);
\draw[clay,line width=.68pt,dash pattern=on 1.65pt off 1pt] (2.130000,1.000000)--(1.368680,1.000000);
\node[inner sep=0pt,text=ink,font=\scriptsize] at (1.749340,1.065000) {$\mathcal F_1$};
\node[inner sep=0pt,text=ink,font=\scriptsize] at (0.847000,1.219000) {$U_2$};
\node[inner sep=0pt,text=ink,font=\footnotesize] at (1.440000,0.170000) {$U_1$};
\node[inner sep=0pt,text=ink,font=\scriptsize] at (1.255000,1.595000) {$L_2$};
\node[inner sep=0pt,text=ink,font=\scriptsize] at (1.690000,1.224000) {$L_1$};
\end{tikzpicture}
\caption{The prescribed planar disk. Each of the eight side strips has
two hinges, drawn dashed. The width $h$ and the narrow channels are
exaggerated to show which plates meet.}
\label{fig:net}
\end{figure}

\subsection{Material patches}\label{sec:patch}
In chart $G_i$, the following sets of material coordinates lie in the
indicated plate interiors. When the entry is $U_j$ the chart is still
$G_i$. Put $D_0=.037 S^2$.
\[
\begin{array}{c|cc}
\text{plates}&x&y\\ \hline
 L_i,\ U_j &[.039,.221] &(D_0,.018]\\
 B &|x-E_i|\le .005 &(0,D_0)\\
 U_j &|x-E_i|\le .005 &(0,.018]\\
 L_i &|x-F|\le .005 &(0,.018]\\
 U_i &|x-F|\le .005 &(0,D_0)
\end{array}
\]
For the additional test rectangles in Sections~\ref{sec:transverse}
and~\ref{sec:remote} we use the same inclusion check. To verify a rectangle,
transform its coordinate intervals by $G_i$ and compare them with
the bounding boxes of the edges. For a diagonal edge $AB$ one can also
check that $\det(B-A,z-A)$ has a fixed nonzero sign as $z$ ranges
over the rectangle. Once all edges are excluded, the crossing count
is constant on the rectangle, so one interior point suffices. Here it
matters which endpoints of the intervals are included.

\subsection{Kinematics}\label{sec:kinematics}
A distance-preserving placement of a plate in three-space is the restriction
of an affine isometric embedding of its plane. Indeed, take three material
points at the vertices of a right isosceles triangle inside the plate.
Their image gives a frame. The differences of squared distances to the
three images determine the in-plane coordinates of every other point.
The remaining normal component has square zero. Pointwise continuity
therefore gives continuous frames. Two distinct points of a hinge suffice
for the affine extensions to agree on the whole hinge line.

Use the frame of $B$ and a continuously chosen unit normal to keep $B$
fixed. Choose the initial normal so that the upper cap has height $h$.
A global reflection is harmless. At either prescribed endpoint,
congruence fixes the distances from every material point to the three
anchors of $B$. These determine its in-plane coordinates and absolute
height. Initially the signs of all nonzero heights agree, as is seen
by taking distances to one point of the upper cap. At a congruent flat endpoint all heights are zero. This
normalization therefore covers both endpoint congruences in
Theorem~\ref{main}.

Extend the chart $G_i$ to space by leaving the height unchanged. A strip
has two parallel hinges. In a perpendicular section write $(a_p,b_p)$
for the displacement along $\mathcal E_i$ from $B$ to $U_i$, and
$(\bar c_p,\bar s_p)$ for the unit direction of increasing $x$ on $U_i$.
The section axes are the positive $x$ and height directions. For the next
strip $\mathcal F_i$ use the positive $y$ direction and
$(\bar s_p,0,-\bar c_p)$ as the two section axes. Its displacement
and the direction of increasing $y$ on $L_i$ give the analogous data
indexed by $q$. Use $r$ for the upper step of branch $j$. The actual
positions in chart $i$ are therefore
\begin{align}
 B(x,y)&=(x,y,0),\nonumber\\
 U_i(x,y)&=(\bar c_p x+a_p,\ y,\ \bar s_p x+b_p),\nonumber\\
 U_j(x,y)&=(x,\ \bar c_r y+a_r,\ \bar s_r y+b_r),\label{eq:positions}\\
 L_i(x,y)&=(\bar c_p x+\bar s_p T+a_p,\ \bar c_q y+a_q,\
                 \bar s_p x-\bar c_p T+b_p),\qquad T=\bar s_q y+b_q.\nonumber
\end{align}
A point at strip coordinate $d$ interpolates between the corresponding
hinge points with parameter $d/h$. In particular the entire segment
from $U_i(F,0)$ to $L_i(F,0)$ is in the material interior, as is the
one from $B(E_i,0)$ to $U_j(E_i,0)$. These statements include the ends
of the segments. Comparisons with a different plate below always use
distinct material points.

\paragraph{Strategy.}
The short strips make the two successive rotations act almost like a
single turn as $h\to0$. We first bound the error uniformly in the
motion. At the first time two upper plates in one pair have both
turned through a small threshold, the transverse patches force the
larger turn to be at least a quarter-turn in the limit. Comparison
with the opposite corner then forces the lower turn on the branch at
threshold to be at least a quarter-turn as well. The order of that
lower plate and the upper plate of its partner now forces contact.
Where their limiting planes agree we follow a path across the actual
strip to decide which plate lies on which side.

\section{Effective turns}\label{sec:effective-turns}

Consider a transverse section through one of the strips, oriented so that
the ray into the nearer plate is the positive horizontal axis.  Take
the section at \(E_j\) for the strip joining \(B\) to \(U_i\), where
\(j=3-i\), and at \(F\) for the strip joining \(U_i\)
to \(L_i\).  The material patches give an open segment of length
\(\ell=10^{-12}\) on each incident plate, measured inwards from its
hinge.  Write \(A,D\) for the unit directions along the strip towards
its far end and into the far plate, respectively.  These segments are
\[
  (x,0),\qquad hA+yD,\qquad 0<x,y<\ell .
\]
Throughout the argument \(0<h<\ell\).  The strip midpoint excludes
\(A=(1,0)\) and \(D=-A\), since either equality puts it at distance
\(h/2\) inside one of the plates.  Identify the section with the complex
plane.  The turns \(\lambda,\nu\in(0,2\pi)\) determined by
\(e^{\mathrm i\lambda}=A\) and \(e^{\mathrm i\nu}=-\overline A D\)
therefore vary continuously.  The far plate has direction
\[
  D=(\bar c,\bar s)=
  \bigl(-\cos(\lambda+\nu),-\sin(\lambda+\nu)\bigr),
  \qquad (a,b)=h(\cos\lambda,\sin\lambda).
\]
Here \((a,b)\) is its actual displacement in the section.

We encode a turn \(\theta\in[0,2\pi]\) by \((u,c,s)\), where
\((c,s)=(\cos\theta,\sin\theta)\) and
\[
  u=\begin{cases}
  1-c & 0\le\theta\le\pi,\\
  3+c & \pi\le\theta\le2\pi.
  \end{cases}
\]
The two ends of the interval are distinguished.  The parameter is
strictly increasing, with \(u(k\pi-\theta)=2k-u(\theta)\) whenever
both arguments belong to the interval and \(k=1,2,3\).  For two turns \(\theta,\phi\), it follows that
\(u(\theta)+u(\phi)-2k\) and \(\theta+\phi-k\pi\) have the same sign,
including zero. For turns \(q,r\), put
\[
  W=u_q+u_r,\qquad
  \Delta=c_qc_r-s_qs_r,\qquad \Sigma=s_qc_r+c_qs_r .
\]
Then \(\Delta^2+\Sigma^2=1\).  At \(W=2,4,6\) the values of \(\Delta\)
are \(-1,1,-1\), respectively.  Indeed at \(2\) the cosines are
opposite and the sines equal, at \(4\) the cosines agree and the sines
are opposite, and reversal \((u,c,s)\mapsto(4-u,c,-s)\) takes \(6\)
to \(2\).  We shall use
\begin{equation}\label{eq:turn-signs}
 \Sigma\ge0\quad(0\le W\le2),\qquad
 \Sigma\le0\quad(2\le W\le4),\qquad
 \Sigma\ge0\quad(4\le W\le6).
\end{equation}
These signs also follow algebraically from
\[
 \Sigma(s_q+s_r)=(c_q+c_r)(1-\Delta),\qquad
 \Sigma(s_q-s_r)=(c_r-c_q)(1+\Delta).
\]
When both parameters are at most \(2\), the first identity applies
with \(c_q+c_r=2-W\).  For \(u_q\le2\le u_r\) and \(W\le4\), the second
applies with \(c_r-c_q=W-4\).  In either case a vanishing multiplier of
\(\Sigma\) forces both sines to vanish.  Interchanging the turns and
reversing both gives the remaining cases.

Clip \(\lambda+\nu-\pi\) to \([0,2\pi]\).  In terms of
\(w=u_\lambda+u_\nu\) the effective turn is
\[
 (u,c,s)=
 \begin{cases}
 (0,1,0) & w\le2,\\
 (1-\bar c,\bar c,\bar s)&2\le w\le4,\\
 (3+\bar c,\bar c,\bar s)&4\le w\le6,\\
 (4,1,0)&6\le w.
 \end{cases}
\]
The preceding identities give the required signs and agreement at
each junction.  Both the effective turn and the actual data are
continuous.  The initial section \(A=(0,1), D=(1,0)\) gives \(u=0\),
and the developed section \(A=D=(-1,0)\) gives \(u=2\).

\paragraph{Uniform error bound.}
For \(\varepsilon=h/\ell\) we have
\begin{equation}\label{eq:turn-clip}
  |\bar c-c|,\ |\bar s-s|,\ |a|,\ |b|\ \le\ \varepsilon .
\end{equation}
The offsets are bounded by \(h\).  For \(w<2\) write
\(d=\cos(\lambda+\nu)\) and \(e=\sin(\lambda+\nu)\).
Both angles are positive with sum less than \(\pi\), so
\(e,\sin\lambda,\sin\nu>0\).  The two rays meet at distances
\[
   x=h\sin\nu/e,\qquad y=h\sin\lambda/e
\]
from their hinges, by \(\sin\nu=e\cos\lambda-d\sin\lambda\).
If both distances were less than \(\ell\), the two plates would meet in their interiors.  Hence \(e\le\varepsilon\).
If \(d\ge0\), the same sine identity and its interchanged form give
\(\sin\nu,\sin\lambda\le e\), making both distances at most \(h\).
Thus \(d<0\), and \(0\le 1+d=e^2/(1-d)\le e\), as required.
For \(w>6\) reverse both turns, reflecting the section.  In the middle
two ranges the directions agree exactly.

\section{Two order tests}\label{sec:two-order-tests}

In chart \(i\) let \(p,q,r\) denote the step data for \(U_i,L_i,U_j\),
respectively.  Use \(\varepsilon\le10^{-14}\), \(S=10^{-5}\),
\(C=\sqrt{1-S^2}\), \(\tau=1-C\), and \(\mu=1/30\).
We compare the point \(P_*=(x_*,y_*)=(13/100,(13/100)\mu)\)
of \(L_i\) with the plane of \(U_j\).  Write \((X,Y,Z)\) for its
actual position.  The transverse coordinate \(\eta\) in that plane
and the signed height \(z\) above it are
\[
 \begin{aligned}
 T&=\bar s_q y_*+b_q,& X&=\bar c_p x_*+\bar s_p T+a_p,\\
 Y'&=Y-a_r=\bar c_q y_*+a_q-a_r,&
 Z'&=Z-b_r=\bar s_p x_*-\bar c_p T+b_p-b_r,\\
 \eta&=\bar c_rY'+\bar s_rZ',&
 z&=\bar c_r Z'-\bar s_rY'.
 \end{aligned}
\]
Retain \(W,\Delta,\Sigma\) for the pair \(q,r\).

\paragraph{The sign test.}
While \(u_p\le\tau\), we have \(c_p\ge C\) and \(0\le s_p\le S\).
Consequently \(|\bar c_p-1|\le10^{-6}\) and
\(|\bar s_p|\le 1.1\cdot10^{-5}\).
Since \(y_*<0.005\), the errors in \(Y'\) from \(c_qy_*\) and in
\(T\) from \(s_qy_*\) are at most \(3\varepsilon\).  Thus
\[
 \begin{aligned}
 |X-x_*|&\le10^{-6}x_*+1.1\cdot10^{-5}|T|+\varepsilon<0.01,\\
 |Z'+s_qy_*|&\le1.1\cdot10^{-5}x_*+10^{-6}y_*+5\varepsilon<10^{-5}.
 \end{aligned}
\]
Rotating by the actual frame of \(r\) gives
\[
 |\eta-y_*\Delta|,\quad |z+y_*\Sigma|
 \ \le\ 3\varepsilon+10^{-5}+2\varepsilon y_*<y_*/10.
\]
If \(\Delta\ge1/4\), then \(0.15y_*<\eta<1.1y_*\).
Both \(P_*\) and the projected coordinates \((X,\eta)\) lie in
the respective interior rectangles
\([0.039,0.221]\times(0.037S^2,0.018]\).
Zero height would identify these two material points.  Moreover
\(|\Sigma|>1/2\) when \(1/4\le\Delta\le1/2\).  We have proved
\begin{equation}\label{eq:turn-band}
 \Delta\ge1/4\ \Longrightarrow\ z\ne0,\qquad
 1/4\le\Delta\le1/2\ \Longrightarrow\ z\Sigma<0.
\end{equation}

One further estimate will fix the orientation at an endpoint.  If
\(u_p=\tau,\ u_r\le\tau,\ s_q\le20S\), then
\begin{equation}\label{eq:turn-positive}
 z>0.
\end{equation}
Indeed \(s_p=S\), \(0\le\bar c_p\le1\), and
\[
 Z'\ge(S-\varepsilon)x_*-(20S+\varepsilon)y_*-3\varepsilon
 >3\cdot10^{-7}.
\]
Now \(\bar c_r>0.99,\ |\bar s_r|\le1.1\cdot10^{-5}\) and
\(|Y'|\le0.01\), giving the assertion.

\paragraph{Order along an interval.}
Suppose \(p,q,r\) vary continuously on a closed interval with
\(u_p\le\tau\) throughout.  At the left endpoint suppose either
\(u_q=u_r=0\) or \(u_p=\tau,\ u_r\le\tau\).  At the right endpoint
suppose \(u_r\ge0.99\).  Under the preceding nonintersection and error
bounds both of the following tests hold on the entire interval.
\begin{align}
 &\bigl[W<4\ \text{and}\ (W<2\ \text{or}\ \Delta<1/2)\bigr]
 \quad\text{or}\quad
 \bigl[2<W<6,\ \Delta>1/4,\ z>0\bigr],
 \label{eq:turn-upper}\\
 &W>2\quad\text{or}\quad\Delta<1/2\quad\text{or}\quad z<0.
 \label{eq:turn-lower}
\end{align}

Each test defines a relatively open set of times. To see that it
is also closed, replace its strict inequalities by weak ones. We show
that the weak inequalities still imply the original test.  In the first alternative of \eqref{eq:turn-upper},
\(W=4\) is excluded by \(\Delta=1\), and \(W=2\) gives \(\Delta=-1\).
The only remaining boundary to check has \(2<W<4,\ \Delta=1/2\).
Here \eqref{eq:turn-signs} and \eqref{eq:turn-band} give \(z>0\),
so the second alternative holds.  In the weak second alternative
neither \(W=2\) nor \(W=6\) is possible and \(z\ne0\).
If \(\Delta=1/4\), then \(z>0\) forces \(\Sigma<0\), hence \(W<4\),
giving the first alternative.  For \eqref{eq:turn-lower} it suffices
to consider \(W\le2,\ \Delta\ge1/2\).  Then \(W<2\) and \(z\ne0\).
At \(\Delta=1/2\) the sign test gives \(z<0\), and for
\(\Delta>1/2\) the weak test already gives \(z\le0\).

At the left endpoint \eqref{eq:turn-upper} holds immediately when
\(W<2\).  Otherwise \(u_p=\tau,\ u_r\le\tau<0.01\), so \(W<6\).
Observe that \(c_q>0.99\) implies \(\Delta>1/2\) here since
\(c_r\ge C>0.999\) and \(0\le s_r\le S\).  Thus if \(\Delta<1/2\)
then \(W<4\), since \(W\ge4\) would give \(u_q>3.99\).
If \(\Delta\ge1/2\), we have \(W>2\) and \(u_q\ge2\).
Indeed \(u_q<2\) would give \(u_q>1.99,\ c_q<0,\ s_q\ge0\), whence
\(\Delta\le0\).  Therefore \(s_q\le0\), and
\eqref{eq:turn-positive} gives \(z>0\).
At the right endpoint, if \(W\le2\), both sines are nonnegative,
\(c_r\le0.01\), and \(c_q\ge-0.01\).  Hence \(\Delta\le0.01\),
proving \eqref{eq:turn-lower}.  Connectedness now propagates both tests.

A useful consequence at any time on the interval is
\begin{equation}\label{eq:turn-start}
 u_p=\tau,\quad u_r\le\tau,\quad u_q\le1
 \quad\Longrightarrow\quad s_q\ge20S .
\end{equation}
Otherwise \(c_q=\sqrt{1-s_q^2}>0.99\), so \(W<2,\ \Delta>1/2\).
Then \eqref{eq:turn-lower} contradicts \eqref{eq:turn-positive}.

\paragraph{The limiting order.}
Consider a limit of configurations satisfying \eqref{eq:turn-upper}
as \(h\to0\), with limiting values
\(c_p=C,\ s_p=S,\ u_q\ge1,\ u_r\ge1\).  In this paragraph all
unindexed quantities denote limits.  We claim
\begin{equation}\label{eq:turn-end}
 W\le4,\qquad c_q\le0,\qquad c_r\le0,\qquad z\ge0.
\end{equation}
The offsets vanish and the barred directions converge to their
clipped values.  The height and one useful identity are
\[
  z=x_*(c_r k-\mu\Sigma),\qquad
  k=S+\mu(1-C)s_q,\qquad c_r=c_q\Delta+s_q\Sigma .
\]
In particular \(0<k<\mu/2\) since \(1-C\le S^2\).
The weak form of \eqref{eq:turn-upper} holds in the limit.

In its second alternative we already have \(z\ge0\).
If \(4<W\le6\), then \(\Delta<1\).  Indeed equality would give
\(c_q=c_r,\ s_q=-s_r\), forcing \(W=4\) unless both directions are
\((1,0)\), in which case \(W\in\{0,4,8\}\).  Since
\(\Delta\ge1/4\), \eqref{eq:turn-signs} yields \(\Sigma>0\).
We have \(c_r\le\Sigma\), trivially for \(c_r\le0\), and otherwise
because \(u_r>3\) forces \(u_q<3\), hence \(c_q\le0\) in the identity
for \(c_r\).  Thus \(c_r k-\mu\Sigma<0\), a contradiction.

In the first alternative \(2\le W\le4\) and \(\Delta\le1/2\),
using \(\Delta=-1\) at \(W=2\).  Now \(u_q,u_r\in[1,3]\), so both
cosines are nonpositive and \(\Sigma\le0\).  For \(\Delta\le0\)
we obtain \(c_r\ge\Sigma\) and \(c_r k-\mu\Sigma\ge0\).
For \(0\le\Delta\le1/2\) we have \(\Sigma\le-1/2\), giving
\(c_r k-\mu\Sigma\ge-k+\mu/2>0\).
In both alternatives \(W\le4\) puts both parameters in \([1,3]\).
This proves \eqref{eq:turn-end}.

If \(c_q=0\), then either \(s_q=1\), or \(u_q=3\) forces
\(u_r=1\), giving \((s_q,s_r)=(-1,1)\).  The interchanged statement
holds when \(c_r=0\).  For either mixed pair of opposite sines we have
\(W=4,\ \Delta=1\) in the limit.  Consequently \(W>2,\ \Delta>1/2\)
eventually along the approximating configurations, so the first
alternative of \eqref{eq:turn-upper} is unavailable.  The \emph{actual}
height is then strictly positive, even when its limit vanishes.

\section{Transverse tests}\label{sec:transverse}

Let $j$ be the partner of branch $i$ and $k$ a branch at the diagonally
opposite corner. Write $p,q,r,v$ for the turns of $U_i,L_i,U_j,U_k$.
Call $k$ \emph{opposite} if the hinges of $U_i,U_k$ with
$\mathcal E_i,\mathcal E_k$ are parallel, and \emph{adjacent} otherwise.
Consider collision-free configurations with $\varepsilon\to0$ and
convergent clipped turns. In the limit tests unbarred symbols denote
limits. By \eqref{eq:turn-clip} the barred directions have the same limits
and the offsets vanish. We use
\[
 .999<1-S^2\le C\le 1-S^2/2 .
\]

\paragraph{Patches used in the tests.}
The hinge joining $U_i$ to $\mathcal E_i$ is horizontal (type $H$)
for even $i$ and vertical (type $V$) for odd $i$. Measure $(X,Y)$
horizontally and vertically into the square from the corner where the
two hinge lines meet. At the primary corners $O,O'$ the pair is
$U_i,U_j$, and at the other corners it is $U_i,U_k$ with $k$ adjacent.
For the lower plates use chart $i$ and the type of $U_i$. Each row
gives an open rectangle in the indicated plate interior.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\hline
Plate and test & First interval & Second interval\\
\hline
Primary $H$ & $(0,.031)$ & $(.03-.005S^2,.03+.005S^2)$\\
Primary $V$ & $(.001S,.031)$ & $(.029,.03-.005S^2)$\\
Primary $H$ & $(.269,.27-.05S^2)$ & $(.01S^2,.271)$\\
Primary $V$ & $(.27-.05S^2,.271)$ & $(0,.271)$\\[2pt]
Other $H$ & $(.00045,.004)$ & $(.003-.00002S^2,.004)$\\
Other $V$ & $(.00045,.004)$ & $(.0029,.003-.00004S^2)$\\
Other $H$ & $(.010,.012-.0001S^2)$ & $(.002,.013)$\\
Other $V$ & $(.012-.00005S^2,.013)$ & $(.002,.013)$\\[2pt]
Lower root $B$, $H$ & $(.23-.05S^2,.231)$ & $(0,.001)$\\
Lower tip $L_i$, $H$ & $(.229,.23-.05S^2)$ & $(.01S,.03)$\\
Lower root $B$, $V$ & $(.003-.0005S^2,.004)$ & $(0,.039S)$\\
Lower tip $L_i$, $V$ & $(.002,.003-.0005S^2)$ & $(.001S,.04S)$\\
\hline
\end{tabular}
\end{center}

\paragraph{Upper plates.}
When $(c_p,s_p)=(C,S)$, the allowed limiting turns satisfy
\begin{align}
 u_r\ge\tau &\ \Longrightarrow\ u_r\ge1, \label{eq:force-partner}\\
 k\text{ adjacent},\quad u_v\le\tau
   &\ \Longrightarrow\ s_v\le S/5 . \label{eq:force-adjacent}
\end{align}
Index the two plates and their turns by $H,V$. For $Y_H=\alpha$ and
$X_V=\beta$ the limiting points
\[
 (X_H,Y_H)=(c_V\beta,\alpha),\qquad
 (X_V,Y_V)=(\beta,c_H\alpha)
\]
coincide in space if $s_H\alpha=s_V\beta$. Reversing the coordinate
along a hinge leaves the transverse displacement unchanged, so the same
equations apply at all four corners. For interior points of the patches
with $s_H,s_V>0$ the collision persists. The exact equations are
\[
 \bar s_H\alpha+b_H=\bar s_V\beta+b_V,\qquad
 X_H=\bar c_V\beta+a_V,\qquad Y_V=\bar c_H\alpha+a_H .
\]
Fix the transverse coordinate on $U_i$. The first equation determines
the other coordinate since its coefficient tends to a positive number.
Both points converge to the stated interior points, so they lie in
their patches for all sufficiently late terms.

For \eqref{eq:force-partner}, assume $\tau\le u_r<1$. Then
$0<c_r\le C$ and $S\le s_r\le1$. If $U_i$ is of type $H$, choose
$\alpha=.03$ and $\beta=.03S/s_r$. Thus $.03S\le\beta\le.03$,
$0<c_r\beta\le.03$ and
$.029<.03C<.03-.005S^2$. These are the first two primary patches.
If $U_i$ is of type $V$, choose $\beta=.27$ and $\alpha=.27S/s_r$. This time
$.27S\le\alpha\le.27$, $0<c_r\alpha\le.27$ and
$.269<.27C<.27-.05S^2$. The second pair of primary patches gives
the collision.

For \eqref{eq:force-adjacent}, suppose $S/5<s_v\le S$. Then
$.999<C\le c_v\le 1-S^2/50$, by $1-c_v=s_v^2/(1+c_v)$.
If $U_i$ is of type $V$, choose $\alpha=.003$, $\beta=.003s_v/S$. We have
$.0006\le\beta\le.003$, so both $\beta$ and $C\beta$ lie in
$(.00045,.004)$, and
$.0029<.003c_v<.003-.00004S^2$.
If $U_i$ is of type $H$, choose $\beta=.012$, $\alpha=.012s_v/S$.
Now $.0024\le\alpha\le.012$, so both $\alpha$ and $C\alpha$ lie in
$(.002,.013)$, and $.010<.012c_v<.012-.0001S^2$.
In each case the two patches at this corner give a collision.

\paragraph{Lower plate and root.}
Under the same threshold condition $(c_p,s_p)=(C,S)$ we have
\begin{equation}\label{eq:force-lower}
 u_q\le1,\quad s_q\ge1/10 \quad\Longrightarrow\quad u_q=1 .
\end{equation}
Otherwise $0<c_q\le1$. Put $d=.23$ for type $H$ and $d=.003$ for type $V$. The material points of $L_i$ and $B$ given by
\[
 (x,y)=(dC,dS/s_q),\qquad (d,c_q y)
\]
coincide in the limit. Indeed $Sx=C s_q y$ and $Cx+S s_q y=d$.
The bounds on $C$ and $dS\le y\le10dS$ put the points strictly inside
the lower tip and lower root patches. At finite height keep $x$ fixed
and set
\[
 y'=\frac{\bar s_p x+b_p-\bar c_p b_q}{\bar c_p\bar s_q}.
\]
This makes the actual height of $L_i$ zero. Its planar coordinates
are $\bar c_p x+\bar s_p(\bar s_q y'+b_q)+a_p$ and
$\bar c_q y'+a_q$. Since $Cs_q>0$, the material coordinates on both
plates again converge to interior points. This proves
\eqref{eq:force-lower}.

\section{The remote comparison}\label{sec:remote}

Use chart $i$ for both $L_i$ and $U_k$. Set
\[
 (x_0,x_1,J)=
 \begin{cases}
  (.31,.70,[.30,.71]) & k\text{ opposite},\\
  (.25,.25,[.24,.26]) & k\text{ adjacent}.
 \end{cases}
\]
Both plate interiors contain $J\times[.002S^2,.025]$. On $L_i$ consider the connected set
\[
 \mathcal R=[x_0,x_1]\times[10S^2,.02].
\]
The actual position $(X,Y,Z)$ of its point $(x,y)$ is
\[
 X=\bar c_p x+\bar s_p(\bar s_q y+b_q)+a_p,\qquad
 Y=\bar c_q y+a_q,\qquad
 Z=\bar s_p x-\bar c_p(\bar s_q y+b_q)+b_p .
\]
Write $T=X$ for $k$ opposite and $T=Y$ for $k$ adjacent. Define
\[
 H_v(x,y)=\bar c_v(Z-b_v)-\bar s_v(1-T-a_v),
 \qquad M=H_v(x_0,.02).
\]

\paragraph{Preservation of sign.}
Suppose $\varepsilon\le10^{-14}$ and the clipped parameters satisfy
\begin{equation}\label{eq:remote-window}
 u_p,u_v\le\tau,\qquad u_q\le1,\qquad s_q\le1/10 .
\end{equation}
We claim that $H_v$ has one strict sign on $\mathcal R$. In particular $M$
keeps its sign along any continuous interval of such configurations.

Indeed, $c_p,c_v\ge C\ge1-S^2$, $0\le s_p,s_v\le S$,
$c_q\ge\sqrt{.99}$ and $0\le s_q\le.1$. The error bounds imply
\begin{align*}
 |\bar c_p-1|,\ |\bar s_p|,\ |a_p|&<.001,\\
 |\bar c_q-1|&<.02,\qquad
 |\bar s_q|<.11,\qquad |a_q|<S^2,\qquad |b_q|<.001,\\
 |\bar c_v-1|&<2S^2,\qquad |a_v|<S^2/10 .
\end{align*}
These strict estimates alone suffice for the claim. In fact,
$|\bar s_q y+b_q|<1$ on $\mathcal R$, so $|X-x|<.004$ and
$8S^2<Y<.021$. To find the point of $U_k$ directly above or below
$(X,Y)$, replace $T$ in the horizontal pair by
\[
 I_v(T)=1-\frac{1-T-a_v}{\bar c_v}.
\]
Since $0\le T\le1$,
\[
 |I_v(T)-T|
 =\left|\frac{(\bar c_v-1)(1-T)+a_v}{\bar c_v}\right|
 <\frac{2.1S^2}{1-2S^2}<4S^2.
\]
Thus the resulting upper material coordinates are in
$J\times[.002S^2,.025]$. The upper height there is
$Z_v=\bar s_v(1-I_v(T))+b_v$, and $H_v=\bar c_v(Z-Z_v)$.
A zero would identify two interior points. This proves the claim by
continuity. The same strict estimates hold eventually along any
convergent sequence with vanishing errors whose \emph{limits} satisfy
\eqref{eq:remote-window}.

\paragraph{Endpoint signs.}
In the following tests assume \eqref{eq:remote-window} in the limit.
First, $M$ is eventually negative if at least one of
\begin{equation}\label{eq:remote-active}
 u_v=\tau,\qquad s_q=1/10,\qquad
 (u_p=\tau\ \text{and}\ s_q\ge20S)
\end{equation}
holds in the limit. At $(x_0,.02)$ the limiting height and separation
are $Z=s_p x_0-.02c_p s_q$ and $c_v Z-s_v(1-T)$. Here $1-T>1/2$,
since $X\le.31+.002S$ and $Y\le.02$. If $u_v=\tau$, then $s_v=S$
and $c_v Z\le.31S$. In either of the remaining cases $s_q\ge20S$,
so $Z\le .31S-.02(.999)(20S)<0$. Both estimates give a strictly
negative limit.

Second, suppose $(c_p,s_p)=(C,S)$ in the limit, and also $s_v\le S/5$
if $k$ is adjacent. Then $M$ is eventually positive. Evaluate the
limiting height at $(x_1,10S^2)$, where $Z\ge Sx_1-S^2$.
For $k$ opposite, $Z\ge.69S$ and $1-X\le1-.70C<.31$, so
\[
 c_v Z-s_v(1-X)\ge .999(.69S)-.31S>0.
\]
For $k$ adjacent, $Z\ge.24S$ and $1-Y\le1$, so
\[
 c_v Z-s_v(1-Y)\ge .999(.24S)-S/5>0.
\]
The strict inequality persists at the indicated point for all
sufficiently late configurations. The sign on $\mathcal R$ then gives $M>0$.

\section{The first simultaneous opening}\label{sec:time}

We show that at each instant one plate in each upper pair has
effective parameter below $\tau$.
Suppose this fails for arbitrarily small heights. Take a sequence $h\to0$
of positive heights and, independently for each, a motion from the folded
configuration reaching a pair with both parameters at least $\tau$.
Truncate and rescale each time interval to $[0,1]$. We may take
$h/\ell\le10^{-14}$.

Denote the four upper parameters by $w_i$. The continuous function
\[
  \max\{\min(w_0,w_3),\ \min(w_2,w_1)\}
\]
starts at zero and reaches at least $\tau$. Take its first time $T$
at level $\tau$. Choose a pair attaining the maximum and order its
members so that $u_p(T)=\tau,\ u_r(T)\ge\tau$. At the other corner
choose $k$ with $u_v(T)\le\tau$. For every $t<T$ we have
\begin{equation}\label{eq:first}
                  u_p(t)<\tau \quad\text{or}\quad u_r(t)<\tau .
\end{equation}
The allowed triples $(u,c,s)$ form a compact set. Pass to a subsequence
on which the indices are fixed and the four turns at $T$ converge.
No convergence of the motions themselves is needed.

At $T$ the limiting data have $c_p=C$, $s_p=S$. By
\eqref{eq:force-partner}, the limit of $u_r$ is at least $1$, so for
all sufficiently late motions $u_r(T)\ge.99$. If $k$ is adjacent,
\eqref{eq:force-adjacent} gives limiting $s_v\le S/5$.

\paragraph{The interval for the order tests.}
For each of these motions let $L$ be the last time in $[0,T]$ with
$u_p=\tau$ and $u_r\le\tau$, or $0$ if there is none. Then
$u_p\le\tau$ on $[L,T]$. Indeed $u_r>\tau$ in a left neighbourhood
of $T$, where \eqref{eq:first} forces $u_p<\tau$ before $T$. A value
$u_p>\tau$ after $L$ would therefore give a later return to $\tau$
strictly before $T$, with $u_r<\tau$. The two endpoint conditions
of Section~\ref{sec:two-order-tests} hold on $[L,T]$. In particular
\eqref{eq:turn-upper} holds at $T$.

\paragraph{The lower turn.}
We claim that the limit of $u_q(T)$ is at least $1$. Otherwise
\eqref{eq:force-lower} gives limiting $s_q<1/10$. For all sufficiently
late motions the bounds \eqref{eq:remote-window} hold at $T$ and the
second endpoint test in Section~\ref{sec:remote} gives $M(T)>0$.

On $[L,T]$ take the last zero $t_0$ of
\[
  \max\{u_v-\tau,\ u_q-1,\ s_q-1/10\},
\]
using $L$ if there is no zero. On $[t_0,T]$ all three terms are
nonpositive. This interval may consist of a single point. By preservation
of sign, $M(t_0)>0$. If $t_0=0$ this contradicts the initial value
$M(0)=-h$. At a zero the constraint $u_q=1$ is impossible since it
would give $s_q=1$. Thus either $u_v=\tau$ or $s_q=1/10$. In the
remaining case $t_0=L>0$, the endpoint estimate \eqref{eq:turn-start}
gives $u_p=\tau,\ s_q\ge20S$. Pass to a further subsequence along which the data at $t_0$ converge.
The three conditions in \eqref{eq:remote-active} define closed sets,
so their union contains the limit. The first endpoint test now gives
$M(t_0)<0$ for all sufficiently late terms, a contradiction.

We can consequently use \eqref{eq:turn-end} at $T$. In the limit
\[
       c_p=C,\quad s_p=S,\quad c_q,c_r\le0,\quad z\ge0 .
\]
For the two mixed pairs of opposite sines the actual sign at $P_*$
is strictly positive eventually.

\section{The unavoidable intersection}\label{sec:final}

Use the configurations at $T$. For any point $A=(X,Y,Z)$ put
\[
 \eta(A)=\bar c_r(Y-a_r)+\bar s_r(Z-b_r),\qquad
 Z_U(A)=\bar c_r(Z-b_r)-\bar s_r(Y-a_r).
\]
Its orthogonal projection onto the plane of $U_j$ is
$\pi_U A=U_j(X,\eta(A))$. In particular $z=Z_U(L_i(P_*))$.
All the positions and projections without limit qualifications in
the arguments below are actual ones at positive height.

\subsection{Two negative limiting cosines}
Suppose $c_q,c_r<0$ in the limit. The limit of $Z_U(L_i(x,y))$ is
\[
         c_r S x + A_0 y,\qquad A_0=-C s_q c_r-s_r c_q.
\]
At $(x_*,\mu x_*)$ this expression is nonnegative, so $A_0>0$.
Its zero ray has slope $m=-c_r S/A_0\in(0,\mu]$. On this ray the
limiting coordinates of the projection onto $U_j$ are $(xD,xN)$, with
\[
 D=C+S s_qm,\qquad N=c_r c_q m+s_r(S-C s_q m).
\]
Since the signed height is zero, $c_r N=c_q m$ and
$s_r N=S-C s_qm$. Thus
\[
 .998<D<1.001,\qquad 0<N\le S+2m<.07,\qquad N\ge S-m.
\]
The strict positivity uses both negative cosines.

For each fixed $x$, take the actual material ordinate
\[
 y_h=\frac{-Z_U(L_i(x,0))}
 {-\bar c_p\bar s_q\bar c_r-\bar s_r\bar c_q}.
\]
The denominator tends to $A_0$, the ordinate tends to $xm$, and
$Z_U(L_i(x,y_h))=0$ exactly. We check the two preimages.
\begin{itemize}
\item If $m\ge10^{-9}$, choose $x=E_i$. Then $D_0<E_i m<.018$,
$|E_iD-E_i|<.005$, and $0<E_iN<.018$.
\item If $m<10^{-9}$, choose $x=F$. Then $0<Fm<.018$,
$.039<FD<.221$ and $D_0<FN<.018$.
\end{itemize}
Section~\ref{sec:patch} gives material points on both plates, with
strict margins in the limit. The same holds for the actual zero for
all sufficiently late terms. This contradicts injectivity.

\subsection{An order comparison across each strip}

For the reverse projection, write
\begin{align*}
 \xi(A)&=\bar c_p(X-a_p)+\bar s_p(Z-b_p),\\
 d(A)&=\bar s_p(X-a_p)-\bar c_p(Z-b_p)-b_q,\\
 \upsilon(A)&=\bar c_q(Y-a_q)+\bar s_q d(A),\\
 Z_L(A)&=\bar c_q d(A)-\bar s_q(Y-a_q).
\end{align*}
Then $\pi_L A=L_i(\xi(A),\upsilon(A))$ projects to the plane of $L_i$.
These identities follow by inversion of the two orthogonal frames.
In particular, for any point $A$ in the plane of $L_i$,
\begin{equation}\label{eq:normal}
 Z_L(\pi_U A)=-Z_U(A)\mathcal N,\qquad
 \mathcal N=\bar s_q\bar s_r-\bar c_p\bar c_q\bar c_r .
\end{equation}
Indeed, $\mathcal N$ is the scalar product of the normals used for
the two signed heights.

Use the open rectangles
\[
 \mathcal C=(.039,.221)\times(D_0,.018),\qquad
 \mathcal T=(.039,.221)\times(10^{-9},.018).
\]
The following rules hold for all sufficiently late terms. In (a)
fix the material coordinates of the target. In (b) they may vary
provided they converge. All limiting coordinates must lie strictly
inside the indicated rectangles.

\begin{enumerate}[label=\textup{(\alph*)}]
\item If $(c_r,s_r)=(0,1)$ in the limit and the target $A$ on $L_i$
has limiting material coordinates in $\mathcal T$ and limiting
$U_j$ projection in $\mathcal C$, then $Z_U(A)<0$.
\item If $(c_q,s_q)=(0,1)$ in the limit and the target $A$ on $U_j$
has limiting material coordinates in $\mathcal T$ and limiting
$L_i$ projection in $\mathcal C$, then $Z_L(A)<0$.
\end{enumerate}

For (a) follow the broken line
\[
 U_i(F,\ell)\ \longrightarrow\ U_i(F,0)\
 \longrightarrow\ L_i(F,0)\ \longrightarrow\ A .
\]
The first three projected vertices tend to $(CF,SF)\in\mathcal C$.
The initial signed height tends to $-\ell$. For (b) use
\[
 B(E_i,\ell)\ \longrightarrow\ B(E_i,0)\
 \longrightarrow\ U_j(E_i,0)\ \longrightarrow\ A .
\]
Here the first three projections tend to $(CE_i,SE_i)\in\mathcal C$,
and the initial signed height again tends to $-\ell$.
Since the projections are affine and $\mathcal C$ is convex, each
broken line projects entirely into $\mathcal C$ for all sufficiently
late terms.

For either broken line, the first two segments belong to the material
interior by Section~\ref{sec:patch} and the strip attachments. On the
last segment the material coordinates are
$((1-t)b+tx,ty)$ with $b=F$ or $E_i$ and $(x,y)\in\mathcal T$.
For $0<t\le.01$ the abscissa differs from $b$ by less than $.005$,
so the narrow patch at $b$ applies. For $.01<t\le1$ the ordinate exceeds
$10^{-11}>D_0$, so the point is in $\mathcal C$. A zero of the signed height would
bring two distinct interior points into contact. By continuity the
height stays negative along each path. This argument uses the full
width of the strip even when the limiting planes coincide.

\subsection{The quarter-turn cases}
Suppose $c_r=0$ and $c_q<0$ in the limit. The final conclusion of
Section~\ref{sec:two-order-tests} gives $s_r=1$. At $L_i(F,10^{-8})$
the limiting signed height is $-c_q10^{-8}>0$. Its projected coordinates
are $(CF+S s_q10^{-8},SF-C s_q10^{-8})$ in the limit, strictly in
$\mathcal C$. This contradicts (a). If $c_q=0$ and $c_r<0$, then
$s_q=1$ and the same test at $U_j(F,10^{-8})$ has limiting signed
height $-c_r10^{-8}>0$. It projects onto $L_i$ at
$(CF+S s_r10^{-8},SF-C s_r10^{-8})$ in the limit, contradicting (b).

It remains to consider $c_q=c_r=0$. The limiting planes agree.
For fixed $A=L_i(x,y)$ the limiting coordinates of $\pi_U A$ are
\[
           (Cx+S s_qy,\ s_r(Sx-C s_qy)).
\]
Whenever these coordinates and $(x,y)$ are both in $\mathcal T$,
the reverse projection of $\pi_U A$ tends back to $(x,y)$ in $L_i$.
Only the following three possibilities remain.
\begin{itemize}
\item For $s_q=s_r=1$, take $(x,y)=(F,SF/2)$. The limiting projected
coordinates $(CF+S^2 F/2,SF(1-C/2))$ lie in $\mathcal T$.
Rule (a) gives $Z_U(A)<0$ and rule (b) gives $Z_L(\pi_U A)<0$.
This contradicts \eqref{eq:normal} since $\mathcal N\to1$.
\item For $(s_q,s_r)=(-1,1)$ take $(x,y)=P_*$. The projection tends to
$(Cx_*-Sy_*,Sx_*+Cy_*)\in\mathcal T$. Rule (a) contradicts the strict
positive height at $P_*$.
\item For $(s_q,s_r)=(1,-1)$ use $P_*$ again. The projection tends to
$(Cx_*+Sy_*,-Sx_*+Cy_*)\in\mathcal T$. Now $\mathcal N\to-1$ and
$Z_U(A)>0$ eventually. Equation~\eqref{eq:normal} contradicts (b).
\end{itemize}

This excludes the putative sequence of motions. Thus for all sufficiently
small positive heights no pair can reach the simultaneous threshold.

\paragraph{Confinement of upper plates.}
Reduce $h_0$ if necessary so that $h_0\le 10^{-14}\ell$. Hold $B$
fixed as in Section~\ref{sec:kinematics}. At any time choose in each
pair a member with $u_p<\tau$.
For this member \(c_p\ge C\) and \(0\le s_p\le S\).
In its chart a point \((x,y,h)\), where \(0\le x\le1\), has displacement
\[
  ((\bar c_p-1)x+a_p,\ 0,\ \bar s_p x+b_p-h).
\]
The absolute values of its first and third components are bounded by
\(2\cdot10^{-9}\) and \(0.000010002\), respectively, by
\eqref{eq:turn-clip}, \(1-C\le S^2\), and \(\varepsilon=h/\ell\le10^{-14}\). The Euclidean length is
therefore less than \(0.0000101\).  Coplanarity would make
\(\bar s_p x+b_p=0\) for two distinct values of \(x\), forcing
\(\bar s_p=b_p=0\).  In the transverse section both unit directions
would then be horizontal.  The exclusions \(A\ne(1,0)\) and \(D\ne-A\)
force \(A=D=(-1,0)\), giving \(u_p=2\), a contradiction.

Thus no planar endpoint is possible. This proves Theorem~\ref{main}.\nobreak\hfill$\square$

\section{The formulation on a disk}\label{sec:verify}
The formulation in Open Math Agents~\cite{oma} uses a single closed polygonal disk
$D$ with a folded map $f$ and a flat map $g$. Here take $D$ to be the
planar development of Section~\ref{sec:cut} and $g(X,Y)=(X,Y,0)$.
On each closed plate, undo its planar isometry and use its original
position in $K_h$ to define $f$. The formulas agree on the hinges, so
$f$ is continuous. Its image is the boundary of $K_h$.
This solid is the convex hull of its eight vertices and has nonempty
interior since $h>0$. The plate
interiors and open hinges constitute $\operatorname{int}D$ and map
bijectively to the complement of the cut on the surface. The exposed cap edges and free ends of the strips form the boundary
of $D$ and fold onto the cut. Thus neither $f$ nor $g$ identifies an
interior point with any other point of $D$.

\paragraph{Topology and triangulation.}
The integer certificates give a triangulation of each cap plate.
Successive triangles attach along boundary arcs, and their outer
edges give the prescribed polygon. Thus each cap plate is a closed disk. For the gluing step, suppose two closed disks meet exactly in a
common nondegenerate boundary arc. Parametrize their boundaries so that
the arc corresponds to the same diameter on the two closed half-disks.
Extend the boundary homeomorphisms over each disk by radial extension
in disk coordinates. Pasting gives a continuous bijection from a closed
disk to the union, hence a homeomorphism by compactness. This argument
applies also to each successive hinge attachment. Splitting each side
strip into two triangles now gives a finite cover of $D$ by nondegenerate
triangles on which $f$ is affine. These subdivisions introduce no new
hinges.

\paragraph{Rigidity on exposed faces.}
Every open plate is connected and maps into the relative interior of
a two-dimensional exposed face. Each open hinge maps into
a prism edge. At such a point the two supporting planes of the incident
facets have independent normals. Any face containing that point in its
relative interior lies in both planes, since a supporting linear
functional maximized at a relative interior point is constant on the
face. Thus a connected subset of $\operatorname{int}D$ mapping into the
relative interior of a two-dimensional exposed face avoids all hinges.
It lies in one open plate, on which $g$ preserves the distances given
by $f$. This verifies the rigidity requirement for the flat map.

In a blooming, rigidity on each open plate extends by continuity
to its closure. The labels of any hinge point represent one point
of $D$ and remain attached. Joint continuity gives continuity in time
at each point, and the absence of overlap gives injectivity on
$\operatorname{int}D$. Thus the motion satisfies the hypotheses of
Theorem~\ref{main}. For $0<h<h_0$ any plane containing the final image
of $D$ would contain $B$ and all four upper plates, a contradiction.

\paragraph{Scope of the Lean proof.}
For every $h>0$, \texttt{Prism.development} verifies the cut through
the eight vertices, the disk and its injective planar development.
\texttt{Prism.counts} gives $17$ plates, $16$ hinges and
$173$ segments in the cut. For all sufficiently small $h>0$,
\texttt{Prism.full\_statement} gives the displacement bound on the
selected closed plates and excludes every planar endpoint.
The theorem \texttt{negative\_answer}
refutes the universal assertion in~\cite{oma}.

Lean uses ultrafilter limits where we pass to convergent subsequences.
It verifies the geometry from integer coordinates. The accompanying
script compares these with Table~\ref{tab:vertices} by exact arithmetic.
The schematic drawings and the results cited for comparison in the
introduction are outside the formalization. The proof gives no
numerical value of $h_0$.

\section*{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6.3 Astra. The author is responsible for the content.

\clearpage
\appendix
\section{Exact coordinates of the cut}\label{app:data}
Use the physical coordinates of the two unit squares in
Figure~\ref{fig:caps}. In Table~\ref{tab:vertices}, $S=10^{-5}$ and
$a=S^2=10^{-10}$. Each column gives a list in increasing index order,
with the first two coordinate columns forming a single list $A$.
Denote concatenation by $\Vert$, reversal by $\operatorname{rev}$ and
deletion of the first entry by $\operatorname{tail}$. The half-turn
$R$ acts entry by entry. With $Q$ the middle cut from $V$ to $W$, put
\begin{align*}
 Q&=T\Vert\operatorname{rev}(R(T)),\\
 U_0&=A,\qquad
 U_3=Q\Vert\operatorname{rev}(\operatorname{tail}(A)),\\
 L_0&=D,\qquad L_3=D',\\
 H&=[(0,0),D'_1]\Vert\operatorname{rev}(\operatorname{tail}(D'))
        \Vert\operatorname{rev}(\operatorname{tail}(R(D))),\\
 B&=H\Vert R(H).
\end{align*}
Here $D'$ is the last column of the table. The other
plates are $U_2=R(U_0)$, $U_1=R(U_3)$, $L_2=R(L_0)$ and $L_1=R(L_3)$.
Join consecutive entries by straight segments and close each plate
by the last-to-first segment. The chain $Q$ stays open.

\begin{table}[htbp]
\centering
\footnotesize
\medmuskip=2mu
\thinmuskip=2mu
\setlength{\tabcolsep}{2.65pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rlllll@{}}
\toprule
$j$ & $A_j$ & $A_{20+j}$ & $T_j$ & $D_j$ & $D'_j$\\
\midrule
1 & $(0,0)$ & $(1-.0015a,.711)$ & $(1,0)$ & $(0,0)$ & $(.075,0)$\\
2 & $(.075,0)$ & $(.985,.711)$ & $(1-.0008a,.0008a)$ & $(.001,.001)$ & $(1,0)$\\
3 & $(.075,.037a)$ & $(.985,.719)$ & $(.28,.0008a)$ & $(.001,.038)$ & $(.974,.026)$\\
4 & $(.2215,.037a)$ & $(.761,.719)$ & $(.28,.271)$ & $(.019,.038)$ & $(.075,.026)$\\
5 & $(.2215,.0002a)$ & $(.761,1-.0015a)$ & $(.97,.271)$ & $(.019,.2215)$ & $(.075,.019)$\\[2pt]
6 & $(.27-.05a,.0002a)$ & $(.739,1-.0015a)$ & $(.97,.015)$ & $(.031,.2215)$ & $(.038,.019)$\\
7 & $(.27-.05a,.272)$ & $(.739,.715)$ & $(.988+.00005a,.015)$ & $(.031,.711)$ & $(.038,.001)$\\
8 & $(.974,.272)$ & $(.974,.715)$ & $(.988+.00005a,.0015)$ & $(.0015a,.711)$ & $(.0018,.001)$\\
9 & $(.974,.016)$ & $(.974,.274)$ & $(.991,.0015)$ & $(.0015a,.239)$ & $(.0018,.001S)$\\
10 & $(.988+.0001a,.016)$ & $(.269,.274)$ & $(.991,.003-.00004a)$ & $(.001,.239)$ & $(.003-.0005a,.001S)$\\[2pt]
11 & $(.988+.0001a,.0018)$ & $(.269,.0004a)$ & $(.9997,.003-.00004a)$ & $(.001,.23-.05a)$ & $(.003-.0005a,.04S)$\\
12 & $(.99,.0018)$ & $(.222,.0004a)$ & $(.9997,.0045)$ & $(.037a,.23-.05a)$ & $(.038,.04S)$\\
13 & $(.99,.003-.00002a)$ & $(.222,.019)$ & $(1-.0008a,.0045)$ & $(.037a,.15)$ & $(.038,.037a)$\\
14 & $(.99955,.003-.00002a)$ & $(.037a,.019)$ & $(1-.0008a,.765)$ & $(0,.15)$ & $(.075,.037a)$\\
15 & $(.99955,.004)$ & $(.037a,.03-.005a)$ & $(.765,.765)$ &  & \\[2pt]
16 & $(.99,.004)$ & $(.031,.03-.005a)$ & $(.765,1-.0008a)$ &  & \\
17 & $(.99,.021)$ & $(.031,.03+.005a)$ & $(.735,1-.0008a)$ &  & \\
18 & $(.985,.021)$ & $(.037a,.03+.005a)$ & $(.735,.72)$ &  & \\
19 & $(.985,.289)$ & $(.037a,.15)$ & $(.5,.72)$ &  & \\
20 & $(1-.0015a,.289)$ & $(0,.15)$ &  &  & \\
\bottomrule
\end{tabular}
\caption{Rational vertices. Read the first two coordinate columns in succession
to obtain the forty vertices of $A$. The remaining columns give $T$,
$D$ and $D'$ in order.}
\label{tab:vertices}
\end{table}

\end{document}